\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=1.1in,includeheadfoot]{geometry}
\usepackage{microtype,enumitem}
\usepackage{tikz}
\usepackage{booktabs}
\usepackage{authblk}
\usetikzlibrary{arrows.meta}
\usepackage[numbers,square]{natbib}
\usepackage[hidelinks,pdfauthor={Anonymous}]{hyperref}
\usepackage{cleveref}
\hypersetup{pdftitle={Extremal problems for total dominating identifying codes},
 pdfkeywords={identifying codes, locating-domination, total domination, girth}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{claim}[theorem]{Claim}
\numberwithin{equation}{section}
\newenvironment{claimproof}{\begin{proof}[Proof of Claim~\theclaim]}{\end{proof}}

\newcommand{\tid}{\gamma_t^{\mathrm{ID}}}
\newcommand{\ld}{\gamma_{\mathrm{LD}}}
\newcommand{\eid}{\gamma^{\mathrm{EID}}}
\newcommand{\tf}{F_{\mathrm{TF}}}
\newcommand{\dif}{\mathbin{\triangle}}
\newcommand{\bit}[2]{\chi_{#1}(#2)}
\newcommand{\ceil}[1]{\lceil #1\rceil}
\newcommand{\caseof}[1]{\par\smallskip\noindent\textit{#1}\enspace}
\title{\bf Extremal problems for total dominating identifying codes}
\author{\bf Tianyu Li\thanks{E-mail: lty1647@126.com}}
\author{\bf Yuhan Ma\thanks{Corresponding author. E-mail: kid4068@163.com}
}
\affil{ \footnotesize School of Mathematical Sciences,
		East China Normal University, Shanghai, 200241, China}
\date{}
\begin{document}
\maketitle

\begin{abstract}
For a connected identifiable graph $G$ with locating-domination number $k$, we determine the maximum of the total dominating identification number $\tid(G)$. For $k\ge5$ this maximum is $3k-s$, where $s$ is the least integer at least four such that $k\le2^s-s-1$. For $k=2,3,4$ the respective maxima are $4,6,9$. Twin-free graphs attain all these values. For triangle-free graphs the maximum is $2k-1$ for every $k\ge2$. We also answer a question of Foucaud and Lehtil\"a by proving that the connected twin-free graphs of girth at least five satisfying $\tid(G)=3|V(G)|/4$ are precisely the eight-cycle and the $3$-coronas of connected graphs of girth at least five. Finally, for every integer $\Delta\ge3$, the largest ratio $\eid(G)/\tid(G)$ among graphs of maximum degree at most $\Delta$ admitting an error-correcting identifying code is $(3\Delta+5)/6$. Infinitely many twin-free graphs of girth at least five attain this ratio.
\end{abstract}

\noindent\textbf{Keywords.} Identifying code, locating-domination, total domination, maximum degree, girth.
\noindent\textbf{Mathematics Subject Classification (2020).}
05C69, 05C35.

\section{Introduction}

Unless otherwise stated, all graphs considered in this paper are finite,
simple, undirected and connected, with $n=|V(G)|\ge3$.
For a vertex $v\in V(G)$, let $N(v)$ and $N[v]=N(v)\cup\{v\}$
denote its open and closed neighbourhoods, respectively.
The degree of $v$ is $d(v)=|N(v)|$, and the minimum and maximum
degrees of $G$ are denoted by $\delta(G)$ and $\Delta(G)$,
respectively.
The distance between two vertices $u$ and $v$ is denoted by $d_G(u,v)$.
For $C\subseteq V(G)$, let $G[C]$ denote the subgraph induced by $C$.
For a positive integer $s$, write $[s]=\{1,\ldots,s\}$.
The path, cycle and complete graph of order $m$ are denoted by
$P_m$, $C_m$ and $K_m$, respectively.
The \emph{girth} of a graph is the length of a shortest cycle,
with the convention that a forest has infinite girth.
A vertex of degree one is a \emph{leaf}, and its neighbour is a
\emph{support vertex}.

Two distinct vertices are \emph{open twins} or \emph{closed twins}
if they have the same open or closed neighbourhood, respectively.
A graph is \emph{identifiable} if it has no closed twins and
\emph{twin-free} if it has neither open nor closed twins.
In particular, a tree of order at least three is twin-free if and
only if no two leaves share a common neighbour.
Given a connected graph $H$ with vertices $x_1,\ldots,x_k$,
the \emph{$3$-corona} $H\circ_3$ is obtained from $H$ by attaching
a path $x_i a_i b_i c_i$ at each vertex $x_i$, where all new
vertices are distinct.
The graph $H$ is called the \emph{core} and the path $a_i b_i c_i$
the \emph{arm} at $x_i$.

For $C\subseteq V(G)$, the \emph{trace} of a vertex $v$ on $C$
is defined by
$
    I_C(v)=N[v]\cap C.
$
The set $C$ \emph{separates} two vertices $u$ and $v$ if
$I_C(u)\ne I_C(v)$.
A vertex $z$ is a \emph{separator} of $u$ and $v$ if
$\{z\}$ separates them.
A set $C$ is a \emph{locating-dominating set}~\cite{Slater}
if the vertices outside $C$ have pairwise distinct nonempty
traces on $C$, and an \emph{identifying code}~\cite{KCL}
if this condition holds for all vertices of $G$.
The members of a code are called \emph{codewords}.
A vertex $v$ is \emph{totally dominated} by $C$ if
$N(v)\cap C\ne\varnothing$.
A locating-dominating set or an identifying code that totally
dominates every vertex of $G$ is called a
\emph{locating-total dominating set} or a
\emph{total dominating identifying code}, respectively.
The latter is also known as a differentiating-total dominating
set in the literature on trees~\cite{HHH,JR,NLG}.
An \emph{error-correcting identifying code}~\cite{JS}
is a set $C\subseteq V(G)$ satisfying
$
    |I_C(v)|\ge3
    $ and $
    |I_C(u)\dif I_C(v)|\ge3
$
for all distinct vertices $u,v\in V(G)$, where $\dif$ denotes
symmetric difference.
The minimum cardinalities of a locating-dominating set,
a total dominating identifying code and an error-correcting
identifying code are denoted by $\ld(G)$, $\tid(G)$ and
$\eid(G)$, respectively, whenever such sets exist.
For $k\ge2$, define
\[
\begin{aligned}
F(k)&=\max\{\tid(G):\ld(G)=k,\,
                     G\text{ is identifiable}\},\\
\tf(k)&=\max\{\tid(G):\ld(G)=k,\,
                     G\text{ is twin-free}\}.
\end{aligned}
\]

Foucaud and Lehtil\"a~\cite[Section~5]{FL23} noted a logarithmic
gap between their upper and lower bounds on the largest possible
value of $\tid(G)$ for a prescribed value of $\ld(G)$.
They also asked which twin-free graphs of girth at least five
attain the bound $\tid(G)\le3n/4$ and which structural restrictions
make $\tid(G)$ comparable to other identification parameters.
In this paper, we determine the exact values of $F(k)$ and $\tf(k)$,
characterize all graphs attaining the $3n/4$ bound under the stated
hypotheses and establish a sharp bound on $\eid(G)/\tid(G)$
in terms of the maximum degree.

Both $F(k)$ and $\tf(k)$ are well defined.
Indeed, a locating-dominating set of size $k$ leaves at most
$2^k-1$ vertices outside it, and the constructions in
Section~\ref{sec:extension} provide twin-free graphs with
locating-domination number $k$ for every $k\ge2$.
Closed twins cannot be separated by any code, whereas $V(G)$
is a total dominating identifying code whenever $G$ is identifiable.
Moreover, at most one vertex in a set of pairwise open twins
can lie outside a locating-dominating set, since any two such
vertices would have the same trace.
For related separation conditions involving open and closed
neighbourhoods, see Chakraborty and Wagler~\cite{CW}.

By the extension argument of Gravier, Klasing and
Moncel~\cite{GKM}, a locating-dominating set $D$ of size $k$
in an identifiable graph can be extended to an identifying
code by adding at most $k$ vertices.
At most $k$ additional vertices are needed to ensure total
domination.
These two steps are closely related.
If the first step adds $a$ vertices, their distinct nonempty
traces on $D$ cover at least $\ceil{\log_2(a+1)}$ vertices
of $D$, all of which are then totally dominated.
Foucaud and Lehtil\"a~\cite{FL23} established the upper bound
$
    F(k)\le 3k-\log_2(k+1)
$
and, for $k=2^r-1$ with $r\ge2$, constructed graphs satisfying
$\tid(G)=3k-2\log_2(k+1)$ and $\ld(G)=k$.
Our first result closes this gap for every $k\ge2$ and shows
that excluding open twins leaves the maximum unchanged.

\begin{theorem}\label{th:fixed}
For $k\ge5$, let $s(k)$ be the least integer $s\ge4$
such that $k\le2^s-s-1$.
Then
\[
    \tf(k)=F(k)=
    \begin{cases}
        4        & \text{if } k=2,\\
        6        & \text{if } k=3,\\
        9        & \text{if } k=4,\\
        3k-s(k)  & \text{if } k\ge5.
    \end{cases}
\]
\end{theorem}

For $k\ge5$, put $r=\ceil{\log_2(k+1)}$, so that
$2^{r-1}\le k\le2^r-1$.
In this range, the rounded upper bound $3k-r$ is attained
precisely when $k\le2^r-r-1$.
For $2^r-r\le k\le2^r-1$, the maximum is $3k-r-1$.
For example, $3k-F(k)$ equals four for $8\le k\le11$
and five for $12\le k\le15$.
The main difficulty arises when extending a minimum
locating-dominating set $D$ to an identifying code requires
the addition of $k$ vertices.
Under the hypotheses of Lemma~\ref{lem:strict}, equality
in the preliminary upper bound forces every nonsingleton
trace class on $D$ to consist of exactly two vertices.
A matching records the pairs that can separate one another,
while a matrix over $\mathbb F_2$ determines which vertices
to retain from the remaining pairs.
The lower-bound construction uses pairs with unique separators
to force codewords and establish the required value of $\ld(G)$.

Foucaud and Lehtil\"a~\cite[Theorem~19]{FL23} proved that every
connected graph $G$ of order at least three admits a
locating-total dominating set of size at most $2\ld(G)-1$.
Theorem~\ref{th:fixed} shows that this bound need not hold
for total dominating identifying codes.
In a triangle-free graph, however, any third vertex adjacent
to one endpoint of an edge separates its endpoints.
This observation leads to the following sharp bound.

\begin{theorem}\label{thm:ld}
Every connected triangle-free graph $G$ of order at least
three satisfies
\[
    \tid(G)\le 2\ld(G)-1.
\]
No twin-free assumption is needed.
The bound is attained for every integer value of $\ld(G)\ge2$.
\end{theorem}

For twin-free graphs of girth at least five, Foucaud and
Lehtil\"a~\cite{FL23} proved that $\tid(G)\le3n/4$ and
characterized the trees attaining equality.
The $3$-coronas were already known to attain this
bound~\cite{FL22}.
They asked whether $C_8$ is the only other graph attaining
equality~\cite{FL23}.
The following theorem answers this question affirmatively.

\begin{theorem}\label{thm:main}
Let $G$ be a connected twin-free graph of order $n\ge3$
and girth at least five.
Then
\(\tid(G)=3n/4
    \Longleftrightarrow
    G\cong C_8 \ \text{or}\ G\cong H\circ_3\)
for some connected graph $H$ of girth at least five,
including the cases $H=K_1$ and $H=K_2$.
\end{theorem}

Our final result concerns the relationship between total
dominating identification and error correction.
The distance conditions for an error-correcting identifying
code ensure that a single error in a trace can be corrected
uniquely, even when the empty trace is included among the
possible original traces.
Foucaud and Lehtil\"a~\cite[Proposition~23]{FL23} showed
that the ratio $\eid(G)/\tid(G)$ is unbounded over graphs
admitting error-correcting identifying codes.
If the maximum degree is at most $\Delta$, however, each
codeword belongs to at most $\Delta+1$ traces.
Counting its neighbours inside and outside the code separately
yields the following optimal comparison factor.

\begin{theorem}\label{th:degree}
If $G$ admits an error-correcting identifying code and has
maximum degree at most $\Delta$, then
\[
    \eid(G)\le n\le
    \frac{3\Delta+5}{6}\,\tid(G).
\]
For every integer $\Delta\ge3$, both inequalities are
equalities for infinitely many twin-free graphs of maximum
degree $\Delta$, minimum degree two and girth at least five.
\end{theorem}

The second inequality requires only that $G$ be identifiable.
Theorem~\ref{th:count} characterizes the codes for which equality
holds.
In the construction attaining both inequalities, the vertices
with singleton traces induce disjoint three-vertex paths.
The edges of these paths force all remaining vertices into
every error-correcting identifying code, even when $\Delta=3$.

The remainder of the paper is organized as follows.
Section~\ref{sec:pre} presents some basic properties of
identifying codes and auxiliary lemmas.
Section~\ref{sec:extension} establishes Theorem~\ref{th:fixed}
by refining the upper bound and constructing twin-free graphs
that attain it.
The proofs of Theorems~\ref{thm:ld} and~\ref{thm:main} are
given in Section~\ref{sec:triangle-free}.
Finally, Section~\ref{sec:degree} establishes a degree bound
and uses its equality conditions to prove Theorem~\ref{th:degree}.
\section{Preliminaries and auxiliary lemmas}\label{sec:pre}
For vertices $z,v\in V(G)$, let $\bit{z}{v}$ be the indicator
of $z\in N[v]$.
Given $C,U\subseteq V(G)$, equality of traces on $C$ partitions
$U$ into \emph{trace classes}.
If there are $t$ such classes, the \emph{deficit} of $U$
with respect to $C$ is defined as $|U|-t$.
We use the identity
\begin{equation}\label{eq:diff}
 I_C(u)\dif I_C(v)=(N[u]\dif N[v])\cap C.
\end{equation}
Thus a vertex $z$ separates $u$ and $v$ precisely when $z\in N[u]\dif N[v]$. Enlarging $C$ preserves every separation and cannot decrease the size of any trace or the distance between any two traces. Since $G$ is undirected, $\bit{z}{v}=\bit{v}{z}$.
By \eqref{eq:diff}, every identifying code meets $N[u]\dif N[v]$ for each pair of distinct vertices $u,v$. Every locating-dominating set meets $\{u,v\}\cup(N[u]\dif N[v])$, since otherwise $u$ and $v$ would both lie outside the set and have equal traces. In particular, if $N[u]\dif N[v]=\{z\}$, then $z$ is the unique separator of $u$ and $v$. Every identifying code contains $z$, and every locating-dominating set meets $\{u,v,z\}$.

If $C$ is a total dominating identifying code, every component of $G[C]$ has order at least three. Total domination excludes isolated vertices, and the endpoints of a $K_2$ component would have identical traces. Thus, if $G[C]$ has $p$ components, then
$
 |E(G[C])|\ge |C|-p\ge \frac{2|C|}{3}.
$
Equality throughout holds precisely when every component is a tree of order three, that is, a copy of $P_3$.

To bound the number of vertices needed for separation, we track the deficit as vertices are added to $C$. Each trace class of size $m$ contributes $m-1$ to the deficit.
The following version of the refinement argument in the proof of Theorem~8 of~\cite{GKM} allows us to specify the set of vertices to be separated independently of the set of available coordinates.

\begin{lemma}\label{lem:refine}
Suppose $C$ gives $t$ trace classes on a set $U$ and $C\cup Q$ separates $U$. Some subset of $Q$ of size at most $|U|-t$ suffices to separate $U$ when added to $C$. The assertion remains valid if $U$ includes a formal element with empty trace on every set.
\end{lemma}
\begin{proof}
As long as a class contains two distinct members, choose a coordinate in $Q$ that separates them. Such a coordinate exists because $C\cup Q$ separates $U$. Adding the coordinate splits at least one class and merges none, so the deficit falls by at least one. The initial deficit is $|U|-t$, and deficit zero means that every class is a singleton. The same argument applies to the formal element because its value is fixed at zero in every coordinate.
\end{proof}

Fix a minimum locating-dominating set $D$ of size $k$ in an identifiable graph $G$. Since $V(G)$ is an identifying code, we can choose a set $A\subseteq V(G)\setminus D$ of minimum size such that $D\cup A$ is an identifying code. Every vertex already has a nonempty trace on $D$, so it suffices to separate all pairs of vertices. Let $R$ be the set of vertices in $D$ with a neighbour in $D\cup A$, and put $a=|A|$ and $\rho=|R|$.

Each trace class on $D$ contains at most one vertex outside $D$, so its contribution to the deficit is at most the number of its vertices in $D$. The total deficit is therefore at most $k$, and Lemma~\ref{lem:refine} with $U=V(G)$ and $Q=V(G)\setminus D$ gives $a\le k$. The traces of the vertices of $A$ on $D$ are distinct nonempty subsets of $R$. Moreover, only vertices in $D\setminus R$ can lack a neighbour in $D\cup A$. Adding a neighbour of each such vertex yields a total dominating identifying code of size at most $k+a+(k-\rho)$. Hence
\begin{equation}\label{eq:basic}
 a\le 2^\rho-1,\qquad
 \tid(G)\le 2k+a-\rho\le 3k-\ceil{\log_2(k+1)}.
\end{equation}
Indeed, $\rho\ge\ceil{\log_2(a+1)}$, and increasing $a$ by one increases the ceiling by at most one. Hence $a-\ceil{\log_2(a+1)}\le k-\ceil{\log_2(k+1)}$, which yields the last inequality and recovers the integer form of the bound in \cite[Theorem~20]{FL23}.

The proof of Lemma~\ref{lem:strict} will require one representative from each of several pairs. Changing a representative alters one diagonal entry of a binary matrix. We will need the rows to be nonzero and pairwise distinct, so it suffices to make the matrix nonsingular.

\begin{lemma}\label{lem:diag}
Let the off-diagonal entries of a square matrix over $\mathbb F_2$ be prescribed. Its diagonal can be chosen so that every nonempty leading principal submatrix is nonsingular.
\end{lemma}
\begin{proof}
We proceed by induction on the order of the leading block. Set the first diagonal entry to one. Suppose the leading block of order $j-1$ has determinant one. In the determinant of the block of order $j$, the coefficient of the new diagonal entry is precisely the preceding determinant, by cofactor expansion. The two possible entries therefore give different determinants in $\mathbb F_2$. Choose the entry giving determinant one. Later choices leave all earlier blocks unchanged.
\end{proof}

For a locating-dominating set $D$ in a triangle-free graph, the condition that every component of $G[D]$ have order at least three is also sufficient for $D$ to be a total dominating identifying code.

\begin{lemma}\label{lem:collision}
Let $D$ be a locating-dominating set in a triangle-free graph $G$. The pairs of distinct vertices with equal traces on $D$ are precisely the following.
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item an isolated vertex $d$ of $G[D]$ and an outside vertex $v$ with $N(v)\cap D=\{d\}$.
\item the two endpoints of a component isomorphic to $K_2$ in $G[D]$.
\end{enumerate}
For each isolated $d$, at most one outside vertex occurs in the first type. In particular, $D$ is a total dominating identifying code if and only if every component of $G[D]$ has order at least three.
\end{lemma}
\begin{proof}
By definition, $D$ separates any two vertices outside $D$. It also separates any two nonadjacent vertices if at least one of them belongs to $D$, since that vertex separates the pair.
Suppose that $d$ and $v$ are adjacent with $v\notin D$. If $d$ has a neighbour $d'\in D$, triangle-freeness implies $d'\notin N(v)$, and $d'$ separates them. Otherwise the trace of $d$ is $\{d\}$, so equality of traces occurs exactly when $N(v)\cap D=\{d\}$.
Finally, for adjacent vertices $d,d'\in D$, triangle-freeness implies that their traces coincide exactly when neither endpoint has any other neighbour in $D$. Equivalently, the edge $dd^\prime$ forms a component of $G[D]$. Uniqueness in the first case follows from the distinct outside traces. For the final assertion, the component condition is necessary by the observation above. Conversely, if every component of $G[D]$ has order at least three, neither type of pair occurs and every vertex of $D$ has a neighbour in $D$. All outside vertices already have a neighbour in $D$.
\end{proof}

In case~(i) of Lemma~\ref{lem:collision}, a second neighbour of $d$ would separate $d$ from $v$ and totally dominate $d$. The next lemma ensures that such a neighbour is available after a suitable choice of the locating-dominating set. The replacement itself works in any connected graph of order at least three.

\begin{lemma}\label{lem:normal}
Every locating-dominating set $D$ in a connected graph of order at least three can be replaced by a locating-dominating set $C$ of the same size such that every isolated vertex of $G[C]$ has degree at least two in $G$.
\end{lemma}
\begin{proof}
Let $B$ be the set of neighbours of those leaves of $G$ that belong to $D$ and are isolated in $G[D]$. For each $b\in B$ choose one such leaf $e_b$. No $b$ belongs to $D$, and the leaves chosen for distinct $b$ are distinct. Thus $E=\{e_b:b\in B\}$ and $B$ have the same size, and $C=(D\setminus E)\cup B$ has size $|D|$.
No vertex of $V(G)\setminus(D\cup B)$ is adjacent to a leaf in $E$. The traces of these vertices on $D\setminus E$ are therefore unchanged and remain nonempty and pairwise distinct. By contrast, each leaf $e_b\in E$ has trace $\{b\}$ on $C$. These singleton traces are distinct and disjoint from $D\setminus E$, so none can coincide with the trace on $C$ of a vertex in $V(G)\setminus(D\cup B)$. Thus $C$ is locating-dominating.
Every vertex of $B$ has degree at least two because $G$ is connected and has order at least three. Each leaf in $C$ has its support vertex in $D\setminus E$ or in $B$, so no leaf is isolated in $G[C]$.
\end{proof}

\section{The exact maximum for a prescribed
locating-domination number}\label{sec:extension}

The next lemma deals with the values of $k$ for which the available subsets of $R$ are nearly exhausted. Its hypotheses include $k=3$ and exclude $k=4$. This distinction is needed for the small examples. Table~\ref{tab:notation} records the sets used in its proof.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lp{.72\linewidth}@{}}
\toprule
Set & Description\\
\midrule
$D,\ A$ & Minimum locating-dominating set and a smallest set added for identification.\\
$R,\ B$ & Members of $D$ with, respectively without, a neighbour in $D\cup A$.\\
$W,\ L$ & Vertices outside $D$ whose traces on $D$ avoid, respectively meet, $B$.\\
$P_B,\ A_B$ & Outside partners of members of $B$ and their separators in $A$.\\
$P,\ A_R$ & Outside partners of members of $R$ and their separators in $A$.\\
$U,\ K$ & Unmatched indices and the union $R\cup P$, respectively.\\
$C_0,\ X$ & Initial choice $A\cup B\cup P_B$ and vertices left for the last refinement.\\
\bottomrule
\end{tabular}
\caption{Notation for the proof of Lemma~\ref{lem:strict}.}\label{tab:notation}
\end{table}

\begin{lemma}\label{lem:strict}
Let $G$ be identifiable with $\ld(G)=k$. If $r\ge2$ is an integer, $2^{r-1}<k\le2^r-1$ and $e=2^r-1-k\le r-1$, then $\tid(G)\le3k-r-1$.
\end{lemma}
\begin{proof}

Fix $D,A,R,a,\rho$ as in Section~\ref{sec:pre}. We argue by contradiction. Equality in \eqref{eq:basic} will force a pairing of vertices. We will use the pairs to replace $R$ by fewer than $r$ vertices while preserving identification and total domination.
Suppose the conclusion fails. Since $r=\ceil{\log_2(k+1)}$, equality holds in the last bound of \eqref{eq:basic}. With $q=k-a$ we obtain $q+\rho\le r$, whence $k\le q+2^{r-q}-1$. For $1\le q\le r$ the right side is largest at $q=1$, since increasing $q$ by one changes it by $1-2^{r-q-1}$ when $q<r$. This would give $k\le2^{r-1}$. Thus $a=k$, and $2^\rho-1\ge k$ implies $\rho=r$.
The traces of $A$ use all but $e$ nonempty subsets of $R$. Here $e=0$ if $r=2$, and $2^{r-1}-(r-1)\ge2$ if $r\ge3$. Each member of $R$ consequently has at least $2^{r-1}-e\ge2$ neighbours in $A$. In particular, deleting a single member of $A$ cannot leave a vertex of $R$ without a neighbour in $A$.

Call a vertex outside $D$ \emph{effective} if it separates two vertices in some initial trace class on $D$. All initial classes in this proof refer to the fixed set $D$. A vertex outside $D$ that is constant on each initial class is called ineffective. Write $B=D\setminus R$.
\begin{claim}\label{cl:effective}
Every initial class meeting $D$ has one member outside $D$. An effective vertex splits just one initial class and has no neighbour in $B$.
\end{claim}

\begin{claimproof}
We claim that the deficit in Lemma~\ref{lem:refine} must equal $k$, for otherwise $a<k$. A class with $p$ members of $D$ contributes $p$ to the deficit precisely when it has an outside member. Hence every class meeting $D$ contains an outside vertex. If a vertex split two classes, adding it first would again give $a<k$.
For any effective vertex $w$, first add $w$ and then refine using only vertices of $A$. Adding $w$ reduces the deficit by one. Lemma~\ref{lem:refine} now requires at most $k-1$ further vertices, and minimality rules out fewer. The resulting extension must consist of $w$ and $k-1$ members of $A$, since the initial deficit is $k$ and $a=k$. Every vertex of $R$ retains a neighbour among these $k-1$ members. If $w$ had a neighbour in $B$, at most $k-r-1$ further vertices would suffice for total domination, giving a code of size at most $2k+(k-r-1)=3k-r-1$, a contradiction. \end{claimproof}

Let $W$ consist of the vertices outside $D$ with trace contained in $R$, and let $L=V(G)\setminus(D\cup W)$. Every member of $A$ is effective, as a coordinate constant on each initial class is redundant in an extension. Thus $A\subseteq W$, and every vertex of $L$ is ineffective. Write $|W|=k+h$, where $0\le h\le e$.
Each $b\in B$ is isolated in $G[D]$. Its class is $\{b,p_b\}$ with $I_D(p_b)=\{b\}$, so $p_b\in L$. Put $P_B=\{p_b:b\in B\}$. In particular $p_b$ is ineffective. Each of these pairs is separated by exactly one member $a_b$ of $A$. Each member of $A$ splits only one initial class, and two members assigned to the same two-element class would make one redundant. Since $b$ has no neighbour in $A$, the vertex $a_b$ must see $p_b$. Write $A_B=\{a_b:b\in B\}$ and $A_R=A\setminus A_B$. Thus $|A_B|=k-r$ and $|A_R|=r$.

\begin{claim}\label{cl:pairs}
The initial classes meeting $R$ are pairs $\{d_i,p_i\}$, where $R=\{d_1,\ldots,d_r\}$ and $p_i\in W$.
\end{claim}

\begin{claimproof}
Let $t$ be the number of classes meeting $R$, and partition $R$ into their intersections with $R$. Each $a_b$ has trace on $D$ equal to a union of parts of this partition, since it splits only $\{b,p_b\}$. The outside member $p$ of any of the $t$ classes has the same trace on $D$ as some $d\in R$. That trace is also a union of parts. If $x,y$ belong to one part, then $d\in I_D(x)$ exactly when $d\in I_D(y)$, so $x\in I_D(d)$ exactly when $y\in I_D(d)$. No vertex of $B$ lies in this trace.
None of these outside members belongs to $A_B$. Indeed, fix $b\in B$. Since $p_b\in L$, Claim~\ref{cl:effective} implies that $p_b$ is ineffective. Moreover, $I_D(p_b)=\{b\}$, so $p_b$ has no neighbour in $R$. It follows that $p_b$ is also nonadjacent to the outside member of every class meeting $R$. Each such member is nonadjacent to $b$ as well, so it cannot separate $b$ and $p_b$. Counting distinct nonempty unions gives $k-r+t\le2^t-1$. If $t\le r-1$, then $k\le r-t+2^t-1\le2^{r-1}$, a contradiction. \end{claimproof}

Write $P=\{p_1,\ldots,p_r\}$. Join two different indices $i,j$ if $p_i$ separates $d_j,p_j$ or $p_j$ separates $d_i,p_i$.

\begin{claim}\label{cl:matching}
The edges on the index set $[r]$ form a matching. An index $i$ is unmatched precisely when $p_i$ is ineffective.
\end{claim}
\begin{claimproof}
For $i\ne j$, the partner $p_i$ separates $d_j,p_j$ exactly when $p_j$ separates $d_i,p_i$. Evidently, the incidences of $p_i$ with $d_j$ and of $p_j$ with $d_i$ both equal that of $d_i$ with $d_j$. Thus each separation test asks whether $p_ip_j$ and $d_id_j$ differ in adjacency. Since $d_i$ and $p_i$ are adjacent, $p_i$ cannot separate its own pair. Nor can it separate $b,p_b$ by the proof of Claim~\ref{cl:pairs}. Every edge at $i$ thus corresponds to a different initial class split by $p_i$. Claim~\ref{cl:effective} gives degree at most one. All classes not meeting $D$ are singletons, so this also accounts for every possible separation by $p_i$.
\end{claimproof}

Since each of the $k$ pairs must be separated and each member of $A$ splits just one pair, the correspondence between pairs and separators in $A$ is bijective. For each matched edge $ij$, use $p_i,p_j$ to separate the pairs at $j,i$, respectively. For each unmatched index $i$ retain the original vertex $a_i$ of $A_R$ separating $d_i,p_i$. There is still one distinct separating vertex per pair. A matched partner splits just the pair at the opposite end of its matching edge, so it cannot coincide with a retained separator. Since $D$ already separates distinct initial classes, the new extension, still denoted by $A$, makes $D\cup A$ an identifying code. All members of $A$ are effective and hence have no neighbours in $B$. If any vertex of $R$ were absent from all $k$ distinct nonempty $D$-traces of vertices in $A$, there would be at most $2^{r-1}-1$ such traces, contrary to $k>2^{r-1}$. Thus $R$ and $B$ remain unchanged. We retain the notation $A_R=A\setminus A_B$.

Let $U$ be the set of unmatched indices, $u=|U|$ and $K=R\cup P$. The $u$ unmatched partners are ineffective by Claim~\ref{cl:matching} and belong to $W\setminus A$. Put
$
 X=(W\setminus A)\setminus\{p_i:i\in U\}$ and $
 C_0=A\cup B\cup P_B
$.
Then $u\le h$, $|X|=h-u$ and $|C_0|=3k-2r$. We will separate and totally dominate $V(G)\setminus X$ by adding at most $u$ vertices to $C_0$ when $r\ge3$. The reason for including $P_B$ is that it supplies all the neighbours still needed by $B$. To recover the distinctions previously made by $R$ on $B\cup L$, one representative from each pair indexed by $R$ suffices.

\begin{claim}\label{cl:reduction}
Choose one $q_i\in\{d_i,p_i\}$ for each $i\in U$. Suppose that $C_0$ together with these choices and possibly other vertices of $R$ separates and totally dominates $K\cup\{a_i:i\in U\}$. Then the enlarged set separates and totally dominates $V(G)\setminus X$.
\end{claim}

\begin{claimproof}
Fix $b\in B$ and consider the coordinates $b,p_b$ of $C_0$. Every vertex of $L$ is ineffective by Claim~\ref{cl:effective} and hence has equal values on these coordinates. The same holds for every vertex of $B$, since $I_D(b)=I_D(p_b)$. No member of $R$ is adjacent to $b$ or $p_b$, and no member of $P$ separates them by the proof of Claim~\ref{cl:pairs}. Among the vertices of $A$, only $a_b$ separates them. Thus $a_b$ is the unique vertex of $V(G)\setminus X$ with values $(0,1)$ on these coordinates, and it has a neighbour $p_b$ in $C_0$. Every vertex of $B\cup L$ has nonempty trace on $B$, whereas the vertices of $K$ and the $a_i$ for $i\in U$ have empty trace there.
On $B\cup L$, the coordinate $d_i$ is represented by $p_i$ for a matched index and by $q_i$ otherwise. These representatives agree with $d_i$ on $L$ by ineffectiveness and on $B$ by nonadjacency. Hence all distinctions on $D$ within $B\cup L$ persist. The only remaining pairs $b,p_b$ are separated by $a_b$. Finally, $B$ and $P_B$ dominate one another, and every vertex of $L$ has a neighbour in $B$.
\end{claimproof}

For later use, fix $j\in U$. The two coordinates $d_j,p_j$ agree on $K$. They agree on $R$ by equality of their $D$-traces. For each $p_i$ we have $\bit{p_j}{p_i}=\bit{p_j}{d_i}=\bit{d_j}{d_i}=\bit{d_j}{p_i}$, using ineffectiveness of $p_j$ and symmetry of incidence. At $a_i$ for $i\in U$ the coordinates differ precisely when $i=j$. We use this freedom once when $r=3$ and simultaneously at all unmatched indices when $r\ge4$.
\smallskip
\caseof{Case 1. $r=2$.}
Here $k=3$ and $h=0$. Both indices are matched. The two vertices of $R$ are nonadjacent since their $D$-traces differ. Thus $p_1p_2$ is an edge and the sole member of $A_B$ has trace $R$ and dominates $K$. On $p_1,p_2,d_1$ the four vertices $d_1,d_2,p_1,p_2$ have respective incidence vectors $101,010,111,110$. By Claim~\ref{cl:reduction}, $C_0\cup\{d_1\}$ is a total dominating identifying code of size $3k-2r+1=6$, a contradiction.
\smallskip
\caseof{Case 2. $r=3$.}
Now $5\le k\le7$. Since $u$ is odd and $u\le h\le2$, there is one unmatched index $\ell$ and one matched edge $ij$. In particular, $k=7$ would give $e=0<h$, which is impossible. We show that $C_0$ separates $K$ and that either choice of $q_\ell$ suffices to dominate $K$ together with $C_0$.
Write subsets of $R$ by concatenating their indices. By Claim~\ref{cl:pairs}, the vertices of $R$ have distinct $D$-traces. Since $B$ has no neighbours in $R$, the closed neighbourhoods in $G[R]$ are distinct as well. Hence $G[R]$ is edgeless or a path $d_1d_2d_3$. The set $A_R$ separates the two members of each pair. Each member of $A_B$ is constant on each pair, so we need only compare pairs whose indices occur in exactly the same traces of $A_B$.

Table~\ref{tab:incidence} gives the incidence vectors on the two matched partners. In each entry the first vector is for $d_t$ and the second for $p_t$. The indices $t$ occur in the order $i,j,\ell$ in the first row and $1,2,3$ in the last two rows. Reversing the path accounts for the matching edge $23$.

\begin{table}[htbp]
\centering\small
\caption{Incidence vectors on the matched partners for $r=3$.}\label{tab:incidence}
\begin{tabular}{@{}llccc@{}}
\toprule
$G[R]$ & Coordinates & First pair & Second pair & Third pair\\
\midrule
Edgeless & $p_i,p_j$ & $(10,11)$ & $(01,11)$ & $(00,00)$\\
Path & $p_1,p_3$ & $(10,11)$ & $(11,11)$ & $(01,11)$\\
Path & $p_1,p_2$ & $(11,10)$ & $(11,01)$ & $(01,01)$\\
\bottomrule
\end{tabular}
\end{table}
If $R$ is independent, the partners use the three singleton traces, leaving $12,13,23,123$ for $A_B$ and $a_\ell$. Any two of these sets cover $R$, so $A_B$ dominates $K$ since $|A_B|\ge2$. By the first row, the only possible collision between different pairs is between $p_i$ and $p_j$. If $A_B$ fails to separate them, its traces must be $ij,123$. The trace of $a_\ell$ is then $i\ell$ or $j\ell$. Since $a_\ell$ is constant on both matched pairs, it separates $p_i$ and $p_j$.

If $G[R]$ is a path, the partners use $12,123,23$, leaving $1,2,3,13$. For any two consecutive indices, only one of these four sets treats them alike. Thus $A_B$ can fail to distinguish only the two ends, and only when its traces are $2,13$. In that case, if the ends are matched to each other, the second row leaves only $p_1$ and $p_3$ to separate. The vertex $a_2$ separates them since its trace is $1$ or $3$. If the matching edge is $12$, the third row already distinguishes the two end pairs.

It remains to check total domination in the path case. At most one index $t$ is absent from all traces of $A_B$, since any two of the four available sets cover at least two indices. If $t=\ell$, a matched partner at a neighbouring index of the path dominates both vertices at $t$. If $t$ is matched, both vertices at $t$ are dominated by $a_\ell$ whenever its trace contains $t$, and by either choice of $q_\ell$ whenever $d_t$ is adjacent to $d_\ell$. The only outstanding possibility is that $t$ and $\ell$ are the two ends. Say $t=1$ and $\ell=3$. Then $A_B$ uses $2,3$ and $a_3$ must use $1$ or $13$, both containing 1. Thus the asserted domination holds.

The two choices of $q_\ell$ agree as closed coordinates on $K$ because $p_\ell$ is ineffective, but differ on $a_\ell$. If $a_\ell$ shares its $C_0$-trace with a member of $K$, that member is unique, and one choice separates them. Otherwise choose a neighbour of $a_\ell$ if one is needed.
To check compatibility, suppose $a_\ell$ has no neighbour in $C_0$. It misses both matched partners and hence both matched vertices of $R$, since it splits only the pair at $\ell$. Its nonempty $D$-trace must be $\{\ell\}$. This is impossible for independent $R$, where $p_\ell$ already has this trace. In the path case only the pair at $\ell$ can meet $a_\ell$ in $K$, and both members of this pair see a matched partner. Consequently, no vertex of $K$ has $C_0$-trace $\{a_\ell\}=I_{C_0}(a_\ell)$. Thus $a_\ell$ is already separated from every vertex of $K$, and we may choose the member of $\{d_\ell,p_\ell\}$ adjacent to $a_\ell$ as $q_\ell$. This ensures both separation and total domination.
\smallskip
\caseof{Case 3. $r\ge4$.}
Of the nonempty subsets of $R$, exactly $e+r$ are absent from the traces of $A_B$. There are $2^{r-1}$ subsets containing a given index and just as many containing exactly one of two given indices. Since $2^{r-1}>2r-1\ge e+r$ for $r\ge4$, the set $A_B$ dominates $K$ and distinguishes different indices. The coordinates in $A_R$ separate the members of each pair. Thus $C_0$ separates $K$.

A separate choice for each $a_i$ might distinguish it from a vertex of $K$ while leaving it indistinguishable from another $a_j$. We make the choices simultaneously. As observed after Claim~\ref{cl:reduction}, changing $q_j$ changes the value at $a_j$ but leaves all values on $K$ and at the other $a_i$ unchanged.
Introduce a single formal element $z_0$ with all incidences zero. For each $i\in U$, let $z_i$ be the unique vertex of $K$ with the same $C_0$-trace as $a_i$ if such a vertex exists, and put $z_i=z_0$ otherwise. Over the field $\mathbb F_2$ form the matrix with entries
$M_{ij}=\bit{q_j}{a_i}+\bit{q_j}{z_i}$ for $i,j\in U$.
Consequently, changing $q_j$ toggles only the diagonal entry $M_{jj}$. Order $U$ arbitrarily and apply Lemma~\ref{lem:diag} to obtain a nonsingular matrix. If $U$ is empty no choices are needed.

The rows are nonzero and distinct. Thus every $a_i$ is separated from its reference in $K$ when one exists. Two $a_i$ with the same old trace have the same reference, so their different rows separate them as well. If $z_i\in K$, a neighbour of $z_i$ in $A_B$ belongs to the shared trace and is distinct from $a_i$, so it dominates $a_i$. Otherwise a nonzero row gives $a_i$ a neighbour among the chosen representatives. This completes the choices.

In Cases 2 and 3 put $C_1=C_0\cup\{q_i:i\in U\}$. By Claim~\ref{cl:reduction}, $C_1$ separates and totally dominates $V(G)\setminus X$. We still have to ensure that each vertex of $X$ receives a nonempty trace different from every other trace.
Include a formal element with empty trace. Every vertex outside $X$ has a nonempty $C_1$-trace, so the formal element forms a singleton class before we introduce $X$. Introducing the vertices of $X$ increases the deficit by at most $|X|$. Since $C_1\cup R$ contains the identifying code $D\cup A$, all actual vertices have distinct nonempty traces on $C_1\cup R$. This set therefore also separates the formal element from every actual vertex. Lemma~\ref{lem:refine} supplies a set $R'\subseteq R$ of size at most $|X|$ that separates the enlarged set when added to $C_1$. The formal element ensures that every actual trace is now nonempty.

Every vertex of $R'$ was already totally dominated. No vertex of $X$ belongs to $C_1\cup R'$, so its nonempty trace gives a neighbour in the code. We have therefore obtained a total dominating identifying code of size at most
$3k-2r+u+|X|=3k-2r+h\le3k-r-1$, contrary to our assumption.
\end{proof}

To attain the upper bounds without introducing open twins, we use pairs with unique separators. As observed in Section~\ref{sec:pre}, each such pair forces its separator into every identifying code. By choosing disjoint triples consisting of a pair and its separator, we also obtain a lower bound on the locating-domination number.
There is a difficulty in using a path $dpa$ to force both ends into a code. If only $a$ separates $d,p$ and only $d$ separates $p,a$, then $d,a$ are open twins. In the construction below the vertices $a_i$ for $i\ge3$ in the core are instead compared with a common vertex $z_2$.

\begin{lemma}\label{lem:lower}
For $s\ge4$ and $s\le k\le2^s-s-1$ there is a connected twin-free graph with $\ld(G)=k$ and $\tid(G)=3k-s$.
\end{lemma}
\begin{proof}
Let $T_i$ be the closed neighbourhood of $i$ in the path on $[s]$ in its natural order. Form $s$ pairs $d_i,p_i$, joining the vertices within each pair and adding all four edges between consecutive pairs. Delete $p_1p_2$.
Add $z_1$ adjacent to $p_2,d_2,d_3,p_3$ and $z_2$ adjacent to $p_1,d_1$. Add a clique on $a_3,\ldots,a_s$, joining each $a_i$ to $z_2,p_1,d_1,d_i$. These are all the edges of the core.
Group its vertices into $B_1=\{d_1,p_1,z_2,a_3,\ldots,a_s\}$, $B_2=\{d_2,p_2,z_1\}$ and $B_i=\{d_i,p_i\}$ for $3\le i\le s$.
Identifying indices with the corresponding $d_i$, the traces on $\{d_1,\ldots,d_s\}$ of $p_i,z_1,z_2,a_j$ are respectively $T_i,\{2,3\},\{1\},\{1,j\}$ for $3\le j\le s$. These $2s$ sets are distinct. In particular, the two-element $T_i$ are $\{1,2\}$ and $\{s-1,s\}$.
\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm, every node/.style={font=\small},
dot/.style={circle,fill,inner sep=1.6pt}]
\foreach \i/\x in {1/0,2/2,3/4,4/6}{
\node[dot,label=above:$d_{\i}$] (d\i) at (\x,0) {};
\node[dot,label=below:$p_{\i}$] (p\i) at (\x,-1.25) {};
\draw (d\i)--(p\i);}
\foreach \i/\j in {1/2,2/3,3/4}{
\draw (d\i)--(d\j) (p\i)--(d\j) (d\i)--(p\j);}
\draw (p2)--(p3)--(p4);
\node[dot,label=below:$z_1$] (z1) at (3,-2.45) {};
\foreach \v in {p2,p3,d2,d3} \draw (z1)--(\v);
\node[dot,label=left:$z_2$] (z2) at (-1.05,0.65) {};
\node[dot,label=above:$a_3$] (a3) at (1.55,1.25) {};
\node[dot,label=above:$a_4$] (a4) at (3.65,2) {};
\draw (z2) to[bend left=26] (a4) (z2)--(a3);
\draw (z2)--(d1) (z2)--(p1) (a3)--(a4);
\foreach \i in {3,4}{
\draw (a\i)--(d\i) (a\i)--(d1) (a\i)--(p1);}
\draw[rounded corners,densely dotted] (5.57,.58) rectangle (6.43,-1.86);
\node at (6,0.88) {$B_4$};
\foreach \v/\x/\y/\pos in {a/8/0/above,q/8/-1.25/below,p/9.6/0/above,d/9.6/-1.25/below}{
\node[dot,label=\pos:$\v_5$] (\v5) at (\x,\y) {};}
\draw (a5)--(p5)--(d5)--(q5)--(a5) (q5)--(p5);
\draw[dashed] (a5)--(d4) (a5)--(p4) (q5)--(d4) (q5)--(p4);
\end{tikzpicture}
\caption{The core for $s=4$ and the attachment for $S_5=\{4\}$. Dashed edges join both $a_5$ and $q_5$ to the whole of $B_4$. Crossings without dots are not vertices.}\label{fig:core}
\end{figure}

Choose $k-s$ further distinct nonempty subsets $S_{s+1},\ldots,S_k$ of $[s]$ avoiding those $2s$ traces. There are $2^s-1-2s\ge k-s$ available sets. For $j>s$ add vertices $d_j,p_j,a_j,q_j$ inducing a complete graph minus $d_ja_j$. Join both $a_j$ and $q_j$ to every vertex of $B_i$ for each $i\in S_j$. There are no further edges. Each set $S_j$ is nonempty, so the graph is connected. Figure~\ref{fig:core} shows the first possible core size with one attachment.
Let $D=\{d_1,\ldots,d_k\}$. The additional outside traces at $p_j,a_j,q_j$ are $\{j\},S_j,S_j\cup\{j\}$, respectively. Hence $D$ is locating-dominating.

Table~\ref{tab:separators} lists pairs whose closed neighbourhoods differ in exactly one vertex. To verify the first two rows, observe that before the deletion of $p_1p_2$ the members of each pair had identical closed neighbourhoods. The deletion changes just the indicated incidences for the first two pairs. Each later addition treats the two members of each of these pairs alike. In the core, $N[z_1]=N[p_2]\setminus\{d_1\}$ and $N[z_2]=N[p_1]\setminus\{d_2\}$. For $3\le i\le s$ the only extra neighbour of $d_i$ compared with $p_i$ is $a_i$, and $N[a_i]=N[z_2]\cup\{d_i\}$. Every comparison just made is within a single group $B_i$, so later attachments preserve it. The final comparisons for $j>s$ follow from the missing edge $d_ja_j$ and the identical core neighbours of $a_j,q_j$.
\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}lll@{}}
\toprule
Pair & Unique separator & Range\\ \midrule
$d_1,p_1$ & $p_2$ &\\
$d_2,p_2$ & $p_1$ &\\
$p_2,z_1$ & $d_1$ &\\
$p_1,z_2$ & $d_2$ &\\
$d_i,p_i$ & $a_i$ & $3\le i\le k$\\
$a_i,z_2$ & $d_i$ & $3\le i\le s$\\
$a_j,q_j$ & $d_j$ & $s<j\le k$\\ \bottomrule
\end{tabular}
\caption{Vertex pairs and their unique separators in the construction of Lemma~\ref{lem:lower}.}\label{tab:separators}
\end{table}
Every locating-dominating set meets the disjoint triples $\{p_2,z_1,d_1\}$, $\{p_1,z_2,d_2\}$ and $\{d_i,p_i,a_i\}$ for $3\le i\le k$. Thus $\ld(G)=k$.

Table~\ref{tab:separators} forces the $2k$ vertices of $D\cup\{p_1,p_2\}\cup\{a_i:3\le i\le k\}$ into every identifying code. They suffice for identification since the $D$-traces within $D$ are $T_i$ for $i\le s$ and $\{i\}$ for $i>s$, all different. Thus the only pairs with equal traces on $D$ are $d_i,p_i$. These pairs are separated by $p_2$ for $i=1$, by $p_1$ for $i=2$, and by $a_i$ for $3\le i\le k$.
For each $j>s$ the only neighbours of $d_j$ are $p_j,q_j$, so total domination costs at least $k-s$ further vertices. Taking all these $p_j$ suffices, since the core vertices of $D$ have neighbours on the original path and all vertices outside $D$ have neighbours in $D$. Hence $\tid(G)=3k-s$.

It remains to exclude open twins. Vertices outside $D$ are distinguished on $D$. For $i\le s$, the open traces of $d_i$ on $D$ are the distinct open neighbourhoods in the path. The endpoint traces are $\{2\}$ and $\{s-1\}$, and each internal trace consists of two indices at distance two. Among the other core vertices the only possible coincidence is $d_2,a_3$, distinguished by $p_2$.
For $i\le s$, a vertex in an attachment with the same open trace as $d_i$ must be an $a_j$ with $i\notin S_j$, and so misses $p_i$ whereas $d_i$ sees it. Finally, for $j>s$ the vertices $d_j$ have empty open trace on $D$ and distinct neighbourhoods $\{p_j,q_j\}$. This proves twin-freeness.
\end{proof}

The threshold in Theorem~\ref{th:fixed} is exactly the number of traces available in Lemma~\ref{lem:lower}. We now compare the threshold with the two upper bounds.

\begin{proof}[Proof of Theorem~\ref{th:fixed}]
For $k\ge5$, put $r=\ceil{\log_2(k+1)}$. For positive integers $s<r$ one has $2^s-s-1<k$. If $k\le2^r-r-1$, then $s(k)=r$ and \eqref{eq:basic} gives the required bound. Otherwise $s(k)=r+1$ and Lemma~\ref{lem:strict} applies, since $2^r-r>2^{r-1}$ for $r\ge3$. In the latter case, we have $k\le2^r-1\le2^{r+1}-(r+1)-1$. In both cases $4\le s(k)\le k$, so Lemma~\ref{lem:lower} attains the bound.
For $k=2,3,4$ the upper bounds are $4,6,9$, respectively, by \eqref{eq:basic} for $k=2,4$ and Lemma~\ref{lem:strict} for $k=3$.
For each of the three upper bounds we give a graph attaining equality.
\smallskip
\caseof{Case $k=2,3$.} Obtain $G$ from $P_{2k}^{\,k-1}$ by adding a universal vertex $w$, where $v_1,\ldots,v_{2k}$ are the vertices of the underlying path in order. Thus two path vertices are adjacent exactly when their indices differ by at most $k-1$. These graphs belong to the family considered in \cite[Proposition~3]{FL23}. In the notation below, a string of indices denotes the corresponding set of path vertices. In the first graph $\{v_1,v_4\}$ gives all three nonempty outside traces. In the second $\{v_1,v_2,v_6\}$ gives the outside traces $12,26,6,126$ at $v_3,v_4,v_5,w$. The order bound $n\le\ld(G)+2^{\ld(G)}-1$ proves minimality in both cases.
In the list $v_1,\ldots,v_k,w,v_{k+1},\ldots,v_{2k}$, consecutive closed neighbourhoods differ in one vertex. Reading along the list, these vertices are $v_{k+1},\ldots,v_{2k},v_1,\ldots,v_k$. Thus every path vertex is forced. Conversely, the traces on the path vertices are distinct intervals of indices, with $w$ alone seeing the entire path. Every vertex has a path neighbour, so the path vertices form a total dominating identifying code.
Nonadjacent path vertices have distinct open neighbourhoods, since for indices $i<j$ at distance at least $k$ in the path, $v_1$ distinguishes them if $i>1$ and $v_{2k}$ distinguishes them if $j<2k$. For the two ends use $v_2$. Adjacent vertices cannot be open twins.
\smallskip
\caseof{Case $k=4$.} Start with three disjoint edges $d_ip_i$ for $1\le i\le3$, adding all four edges between consecutive pairs and no edges between the first and third. Attach a leaf $a_i$ to each $d_i$. Add $d_4,p_4,a_4,q_4$ inducing a complete graph minus $d_4a_4$. Join both $a_4,q_4$ to $d_1,p_1,d_3,p_3$.
On $D=\{d_1,d_2,d_3,d_4\}$ the traces at $p_1,p_2,p_3$, the three leaves and $p_4,a_4,q_4$ are $12,123,23$, then $1,2,3$, then $4,13,134$. Here a string of indices represents a subset of $D$. For each $i$, only $a_i$ separates $d_i,p_i$, so the four disjoint triples force $\ld(G)=4$.
All $a_i$ are forced into an identifying code. Only $d_4$ separates $a_4,q_4$, and the leaves force $d_1,d_2,d_3$ by total domination. A neighbour of $d_4$ is also necessary. These eight forced vertices together with $p_4$ suffice, since only the pairs $d_i,p_i$ agree on $D$. Each of the first three $d_i$ is the sole neighbour of $a_i$. Thus the private leaves exclude open twins involving $d_1,d_2,d_3$, and only $d_4$ has empty open trace on $D$. Thus all three examples are twin-free.
\end{proof}

\section{Total dominating identifying codes in triangle-free graphs}\label{sec:triangle-free}

A connected triangle-free graph of order at least three is identifiable since closed twins would be adjacent, and a further neighbour of either vertex would complete a triangle. To prove Theorem~\ref{thm:ld}, we use Lemma~\ref{lem:normal} to choose a minimum locating-dominating set and Lemma~\ref{lem:collision} to identify the pairs it fails to separate. One additional vertex suffices for each isolated vertex or $K_2$ component of the induced subgraph. If the set is independent, two isolated vertices can share the same choice.

\begin{proof}[Proof of Theorem~\ref{thm:ld}]
Let $k=\ld(G)$ and normalize a minimum set as in Lemma~\ref{lem:normal}. Denote the normalized set by $C$. Let $i$ be the number of isolated vertices of $G[C]$ and $m$ the number of $K_2$ components of $G[C]$.
For each isolated $c\in C$, there is at most one outside vertex $v_c$ with trace $\{c\}$. Choose a neighbour $w_c$ different from $v_c$ if $v_c$ exists since $d_G(c)\geq2$. If $v_c$ does not exist, choose any neighbour. When $v_c$ exists, $w_c$ separates $c$ and $v_c$, since triangle-freeness forbids the edge $w_c v_c$.
For each $K_2$ component choose an outside neighbour of either endpoint. Connectedness and $n\geq3$ ensure existence, and triangle-freeness forbids adjacency to both endpoints, so this vertex separates the endpoints.

Let $X$ be the union of the chosen vertices. Every isolated member of $C$ now has a code neighbour. Every other vertex already has a neighbour in $C$. Lemma~\ref{lem:collision} says that all previously unseparated pairs have now been separated. Previously separated pairs remain separated upon enlarging the code. Thus $C\cup X$ is a total dominating identifying code. If $i+m\leq k-1$, its size is at most $2k-1$.

The only remaining case $i+m=k$ forces $C$ to be independent, since $i+2m\le k$. We claim that there is an outside vertex $w$ with at least two neighbours in $C$. Otherwise, all outside traces would be singletons. Since these traces are pairwise distinct and $C$ is independent, every $c\in C$ would have at most one neighbour, contradicting $d_G(c)\geq2$. Choose this same $w$ for all its neighbours in $C$. It cannot be any private $v_c$, since its trace has size at least two. Thus it is an admissible choice for each of these vertices and at least two choices coincide. We obtain $|X|\leq k-1$ here as well.

For sharpness we use the tree in the discussion following Theorem~19 of \cite{FL23}, where it gives equality for locating-total domination. For each integer $r\ge1$, let $J_r$ be the tree obtained from a vertex $x$ by adding a leaf $d$ adjacent to $x$ and attaching $r$ paths $x a_j b_j c_j$, $1\le j\le r$, whose only common vertex is $x$. Any dominating set meets each disjoint pair $\{b_j,c_j\}$ and the pair $\{x,d\}$, so $\ld(J_r)\geq r+1$. The set $\{x,b_1,\ldots,b_r\}$ is locating-dominating. The outside traces are $\{x\}$ at $d$, $\{b_j\}$ at $c_j$, and $\{x,b_j\}$ at $a_j$. Thus $\ld(J_r)=r+1$.
Any total dominating identifying code contains $x$ and every $b_j$ to totally dominate the leaves, and every $a_j$ to separate $b_j,c_j$. Consequently $\tid(J_r)\ge2r+1$. The upper bound just proved gives the reverse inequality.
\end{proof}

Let $b$ denote the number of support vertices of $G$. For a triangle-free graph $G$ of order $n\ge5$, Theorem~\ref{thm:ld} and \cite[Lemma~4]{FL22} yield
$
 \tid(G)\le\min\{n-b,\,2\ld(G)-1\}.
$
In particular, $\tid(G)\le3n/4$ whenever $b\ge n/4$ or $\ld(G)\le3n/8+1/2$. For twin-free graphs of girth at least five, the same bound holds without either numerical condition~\cite{FL23}.
To prove Theorem~\ref{thm:main}, we first recall the transfer argument from the proof of Theorem~13 in \cite{FL23} and make explicit the strict inequality obtained by pruning a spanning tree. These two steps show that an equality graph has a twin-free spanning tree and that every such tree is a $3$-corona. We then use edge exchanges to determine which additional edges preserve equality.

\begin{lemma}\label{lem:transfer}
If $T$ is a spanning tree of a graph $G$ of girth at least five, every total dominating identifying code of $T$ is one of $G$.
\end{lemma}
\begin{proof}
Let $C$ be a total dominating identifying code of $T$. Every vertex retains a neighbour in $C$ when we restore edges. Moreover, each component of $T[C]$ has at least three vertices, so each component of $G[C]$ also has at least three vertices.
Suppose that two vertices $u,v$ outside $C$ have equal traces in $G$. If the common trace is a singleton, the nonempty traces in $T$ must already have been equal. If the common trace contains two vertices $a,b$, then $uavbu$ is a four-cycle in $G$. Both cases are impossible. Hence $C$ is locating-dominating in $G$, and Lemma~\ref{lem:collision} excludes all remaining trace coincidences.
\end{proof}

The next lemma isolates the strict inequality in the pruning argument of Foucaud and Lehtil\"a~\cite{FL23}.

\begin{lemma}\label{lem:prune}
If a twin-free graph $G$ of girth at least five has no twin-free spanning tree, then $\tid(G)<3n/4$.
\end{lemma}
\begin{proof}
Choose a spanning tree $T$ minimizing the number of leaves minus the number of supports. This difference counts the excess leaves after one leaf per support is set aside. Since $T$ is not twin-free, at least two leaves share a support, so this difference is positive. Moreover, $T$ cannot be a star, since any extra edge of $G$ would then form a triangle and the star itself has twins.

At each support retain just one incident leaf, choosing a leaf of $G$ whenever there is one. There is at most one such leaf per support. Delete the other leaves to obtain $T'$. Every support of $T$ retains a leaf and a nonleaf neighbour, so the support set is unchanged and no new leaf is created. As $T$ is not a star it has at least two supports. Hence $T'$ is twin-free of order $n'\ge4$, with $n'<n$.

Let $u$ be a deleted leaf at $v$. By the choice of retained leaves, $u$ has a neighbour $x\ne v$ in $G$. If $x$ were an internal nonsupport of $T$, replacing $uv$ by $ux$ would create a support without changing the leaf count. If $x$ were a leaf, this exchange would remove one leaf and turn $x$ into a support. Only the former support of $x$ could cease to be a support, since $v$ retains a leaf. Either exchange contradicts minimality. Thus $x$ is a support of $T$.

By \cite[Corollary~12]{FL23}, there is a total dominating identifying code $C$ of $T'$ of size at most $3n'/4$. All supports belong to $C$. By Lemma~\ref{lem:transfer}, $C$ works in $G[V(T')]$. Every deleted vertex has at least two neighbours in $C$, including $v,x$. Equality of the trace of a deleted vertex with that of another outside vertex would give a four-cycle. The graph induced by $C$ has no isolated vertex or isolated edge, so Lemma~\ref{lem:collision} gives $\tid(G)\le|C|\le 3n'/4<3n/4$.
\end{proof}

For a core tree of order $k\geq2$, the 3-corona decomposition is determined by its leaves. The leaves are the $c_i$, their neighbours are the $b_i$, the other neighbours of the $b_i$ are the $a_i$, and the remaining vertices are the $x_i$. In particular, there are exactly $k$ leaves. Each support $b_i$ and each $a_i$ has degree two, and each core vertex is incident with exactly one arm. Consequently, changing the number of leaves, increasing either of the two prescribed degrees, or forcing two arms at one core vertex rules out every possible $3$-corona decomposition. The one-vertex core gives $P_4$, whose two possible orientations are irrelevant to the exchange lemma because its diameter is three.

\begin{lemma}\label{lem:exchange}
Let $H$ be a tree on $k$ vertices and $T=H\circ_3$. Let $uv$ be a nonedge of $T$ with $d_T(u,v)\geq4$, and suppose that at least one endpoint lies outside the core. Unless $k=2$ and $uv=c_1c_2$, the graph $T+uv$ has a twin-free spanning tree that is not a 3-corona. In the exception, $T+uv=C_8$.
\end{lemma}
\begin{proof}
For $k=1$ no such edge exists, so assume $k\geq2$. Call $\{x_i,a_i,b_i,c_i\}$ the $i$th quadruple. The endpoints belong to different quadruples since each quadruple has diameter three. Adding $uv$ creates one cycle, consisting of $uv$ and the $u,v$-path in $T$. In each case we delete an edge of that path and denote the resulting spanning tree by $T'$. To verify that $T^\prime$ is twin-free, it suffices to check that its leaves have distinct supports.

\caseof{Case 1. An endpoint is $a_i$.}
Write the other endpoint as $v\in\{x_j,a_j,b_j,c_j\}$, with $j\neq i$, and first delete $x_i a_i$. The only possible new leaf is $x_i$, occurring when $x_i$ is a leaf of $H$. The only old leaf that can disappear is $c_j$, occurring when $v=c_j$. The surviving old leaves have their distinct old supports $b_h$. If $x_i$ becomes a leaf its support is a core vertex, so no two leaves have a common support.
If only $x_i$ becomes a leaf, the new tree has $k+1$ leaves. If only $c_j$ ceases to be a leaf, it has $k-1$. Either count excludes a $3$-corona, leaving two cases with $k$ leaves. Suppose first that $x_i$ is not a leaf of $H$ and $v\ne c_j$. If $v=x_j$, the leaves $c_i,c_j$ force two arms at $x_j$. If $v=a_j$, the vertex immediately preceding the support $b_j$ has degree three. If $v=b_j$, the support of $c_j$ itself has degree three. Each possibility rules out a $3$-corona.
It remains to consider $v=c_j$ with $x_i$ a leaf of $H$. If $k\geq3$, let $x_h$ be the neighbour of the leaf $x_i$ in $H$. The new leaf $x_i$ is supported by $x_h$, whose degree is $d_H(x_h)+1\geq3$, again impossible. If $k=2$ and $v=c_j$, delete $x_i x_j$ instead. The three leaves are $x_i,x_j,c_i$, with distinct supports $a_i,a_j,b_i$. Thus $T'$ is twin-free and has three leaves, whereas a 3-corona on eight vertices has two.
\smallskip
\caseof{Case 2. No endpoint is an $a$-vertex, and an endpoint is $b_i$.}
Now $v\in\{x_j,b_j,c_j\}$. Delete $a_i b_i$. The new leaf $a_i$ is supported by $x_i$, while $c_i$ retains support $b_i$. All other surviving leaves have distinct old $b$-supports, so the tree is twin-free. If $v\neq c_j$ there are $k+1$ leaves.
If $v=c_j$, there are $k$ leaves. When $d_H(x_i)\geq2$, the support $x_i$ of the new leaf has degree at least three. When $d_H(x_i)=1$ and $k\geq3$, its neighbour $x_h$ in $H$ has degree at least two in $H$. The support $x_i$ has degree two but its other neighbour $x_h$ has degree at least three in $T'$, whereas that vertex must have degree two in any 3-corona. For $k=2$ and $v=c_j$, delete the core edge instead. The leaves are again $x_i,x_j,c_i$, with respective supports $a_i,a_j,b_i$. This gives three leaves instead of two.
\smallskip
\caseof{Case 3. The added edge is $c_i x_j$.}
Delete $b_i c_i$. The vertex $c_i$ remains a leaf, now supported by $x_j$, and $b_i$ becomes a leaf supported by $a_i$. These supports are distinct from each other and from every remaining old $b$-support. There are $k+1$ leaves, so the twin-free tree is not a 3-corona.
\smallskip
\caseof{Case 4. The added edge is $c_i c_j$.}
If at least one of $x_i,x_j$ is not a leaf of $H$, choose the indices so that $d_H(x_i)\geq2$. Now delete $b_i c_i$ and let $T'=T+c_i c_j-b_i c_i$. The new leaves $b_i,c_i$ have supports $a_i,c_j$, respectively, while $c_j$ is no longer a leaf. All supports are distinct, so $T'$ is twin-free and has exactly $k$ leaves. If $d_H(x_i)\geq2$, then the leaf $b_i$ has support $a_i$, whose other neighbour $x_i$ has degree at least three in $T'$. This excludes a $3$-corona.
Suppose that both $x_i,x_j$ are leaves of $H$. For $k\geq3$, let $x_h$ be the neighbour of $x_i$ in $H$, so $h\notin\{i,j\}$. The unchanged leaf $c_h$ forces the arm $x_h a_h b_h c_h$ in every possible 3-corona decomposition. The new leaf $b_i$ forces the second arm $x_h x_i a_i b_i$. The same core vertex would have two arms, which is impossible. For $k=2$, the added edge simply closes the eight-vertex path into $C_8$, the claimed exception.
\end{proof}

We can now combine the strict bound from pruning with the edge exchanges. The key point is that equality constrains \emph{every} twin-free spanning tree of $G$.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose $\tid(G)=3n/4$. Lemma~\ref{lem:prune} gives a twin-free spanning tree. For any such tree $T$, Lemma~\ref{lem:transfer} and the tree bound yield $3n/4=\tid(G)\le\tid(T)\le3n/4$. Hence every twin-free spanning tree is a $3$-corona by \cite[Theorem~16]{FL23}. Fix one of them and write it as $T=H_0\circ_3$.
If every edge of $G$ outside $T$ has both endpoints in its core, then $G$ is the 3-corona of the graph induced by this core, as required. Otherwise choose an added edge $uv$ touching an arm. Its endpoints have tree distance at least four because $G$ has no triangles or four-cycles. Lemma~\ref{lem:exchange} supplies a twin-free spanning tree of $G$ that is not a $3$-corona, a contradiction, except when $|H_0|=2$ and $uv=c_1c_2$. In that exception any other added edge would be nonexceptional (the only possible core edge is already present), so $G=C_8$.

Conversely, consider $H\circ_3$. Total domination of $c_i$ forces $b_i$ into the code. Separating $b_i,c_i$ forces $a_i$, and separating $a_i,b_i$ requires at least one of $x_i,c_i$. Thus each quadruple contributes at least three codewords. Take all vertices of the arms. The traces of $x_i,a_i,b_i,c_i$ are respectively $\{a_i\}$, $\{a_i,b_i\}$, $\{a_i,b_i,c_i\}$ and $\{b_i,c_i\}$. Different arms give disjoint nonempty traces, and every vertex has a code neighbour. This proves equality, including the case $H=K_1$.

Finally, label $C_8$ cyclically by $0,\ldots,7$ and let $M$ be the complement of a total dominating identifying code. The set $M$ cannot contain $i,i+2$, since $i+1$ would have no code neighbour. Nor can it contain $i,i+3$, since only those two vertices separate $i+1$ and $i+2$. All indices are taken modulo eight. Relative to any one member of $M$, the only possible other members are its two neighbours and its antipode. Any two of these three candidates have distance two or three. Hence $|M|\le2$. Conversely, deleting $0,1$ leaves six consecutive codewords. They induce a path and totally dominate the cycle, and the two outside traces are $\{7\}$ and $\{2\}$. Lemma~\ref{lem:collision} gives a code of size six.
\end{proof}

\section{Error-correcting identifying codes in graphs of bounded maximum degree}\label{sec:degree}

By \eqref{eq:diff}, a graph admitting an error-correcting identifying code is identifiable. The trace size requirement also implies $\delta(G)\ge2$. To bound the order of the graph, we need only identifiability. For a total dominating identifying code $C$, write $e(C,V(G)\setminus C)$ for the number of edges with exactly one endpoint in $C$. Counting the edges inside $C$ and across the cut separately gives the following bound and specifies the structure needed for sharpness.

\begin{theorem}\label{th:count}
Let $G$ be identifiable with maximum degree at most $\Delta$. Every total dominating identifying code $C$ satisfies $|C|\ge 6n/(3\Delta+5)$. Equality in this unrounded bound holds if and only if all the following conditions hold.
\begin{enumerate}
\renewcommand{\labelenumi}{(\roman{enumi})}
\item Every vertex in $C$ has degree $\Delta$ in $G$.
\item Every component of $G[C]$ is a copy of $P_3$.
\item For each $c\in C$ exactly one vertex outside $C$ has trace $\{c\}$ on $C$.
\item Every other vertex outside $C$ has exactly two neighbours in $C$.
\end{enumerate}
Every total dominating identifying code satisfying conditions~(i)--(iv) is minimum.
\end{theorem}
\begin{proof}
Put $k=|C|$. By the component bound in Section~\ref{sec:pre}, $|E(G[C])|\ge2k/3$, with equality precisely when every component of $G[C]$ is a copy of $P_3$.
Let $m$ be the number of singleton traces outside $C$. Since the traces are distinct, $m\le k$. Each other outside vertex contributes at least two edges to the cut. Consequently,
\(e(C,V(G)\setminus C)\ge m+2(n-k-m)\ge2(n-k)-k.\)
Summing the degrees in $C$ and applying both edge counts gives
\[
 \Delta k\ge \sum_{v\in C}d(v)
 =2|E(G[C])|+e(C,V(G)\setminus C)
 \ge 4k/3+2(n-k)-k.
\]
Rearranging gives $6n\le(3\Delta+5)k$. Equality in the first inequality means that every vertex in $C$ has degree $\Delta$ in $G$. Equality in the internal edge count is equivalent to condition~(ii). For the cut count to be exact, all $k$ singleton traces must occur outside $C$ and every remaining outside trace must have size two. Conversely these conditions make each inequality an equality. The bound applies to every code, so a code attaining it is minimum.
\end{proof}

Theorem~\ref{th:count} gives both the numerical bound and a description of equality. We construct the required induced paths and singleton traces first. We then raise the degrees of the codewords without introducing short cycles. Finally, we check the trace distances and prove that every vertex is necessary for error correction.

\begin{proof}[Proof of Theorem~\ref{th:degree}]
By \eqref{eq:diff}, enlarging an error-correcting identifying code to $V(G)$ preserves both requirements for error correction. Hence $\eid(G)\le n$. Since $G$ is identifiable, Theorem~\ref{th:count} applied to a minimum total dominating identifying code gives $n\le(3\Delta+5)\tid(G)/6$. To attain both bounds we need equality in the degree count and must also force every vertex into every error-correcting identifying code.

Fix $\Delta\ge3$ and an even integer $t\ge2\Delta+12$. Read indices modulo $t$. Begin with $t$ disjoint paths $a_i b_i c_i$ and let $C$ consist of their $3t$ vertices. For $x\in\{a,b,c\}$ give each $x_i\in C$ a new neighbour $x'_i$. Add the edges of the $t$ paths $a'_i b'_{i+1} c'_{i+2}$. For each $i$ add a vertex $w_i$ with neighbours $a_i,c_{i+3}$. Each $b_i$ has two original neighbours and its primed neighbour. Each $a_i,c_i$ has one original neighbour, its primed neighbour and one neighbour of the form $w_j$. Thus all vertices of $C$ now have degree three. The paths $a_i a'_i b'_{i+1} b_{i+1}$ connect successive original components. The shifts are illustrated in Figure~\ref{fig:shift}.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
dot/.style={circle,fill,inner sep=1.55pt}]
\foreach \j/\idx in {0/i,1/i+1,2/i+2,3/i+3}{
\foreach \v/\x in {a/0,b/.95,c/1.9}{
\draw[gray] (3*\j+\x,0)--(3*\j+\x,1.6);
\node[dot,label={[fill=white,inner sep=.6pt]above=3pt:$\v_{\idx}$}] (\v\j) at (3*\j+\x,0) {};
\node[dot,label={[fill=white,inner sep=.6pt]below=3pt:$\v'_{\idx}$}] (p\v\j) at (3*\j+\x,1.6) {};
}
}
\foreach \j in {0,1,2,3}{\draw (a\j)--(b\j)--(c\j);}
\draw[thick] (pa0) to[bend left=58] (pb1) to[bend left=58] (pc2);
\node[dot,label=below:$w_i$] (w) at (5.45,-0.5) {};
\draw (a0) to[bend right=34] (w) to[bend right=34] (c3);
\end{tikzpicture}
\caption{Four consecutive paths in $C$. The vertical edges match their vertices to the primed vertices. Of the remaining edges we show only the path $a'_i b'_{i+1}c'_{i+2}$ and the two edges at $w_i$. The vertices for auxiliary edges are omitted.}\label{fig:shift}
\end{figure}

Put $d=\Delta-3$ and $q=\lfloor d/2\rfloor$. On each of the three sets $\{x_i:i\in\mathbb Z_t\}$, form an auxiliary graph by joining indices at cyclic distances $4,\ldots,q+3$, using no such distances if $q=0$. For odd $d$ include also the antipodal matching. Each specified distance below $t/2$ gives two different neighbours, and $q+3<t/2$. The antipodal matching adds one neighbour when needed. Thus each auxiliary graph is simple and $d$-regular. For every auxiliary edge add a new vertex adjacent just to its two ends. The auxiliary edges themselves are omitted. There are $3td/2$ new vertices, and the degree of each vertex of $C$ goes up by $d$. The primed vertices $b'_i$ have degree three, while $a'_i,c'_i,w_i$ and all vertices added for auxiliary edges have degree two. In particular, $d=0$ requires no auxiliary edges. The $3t$ original vertices, $3t$ primed vertices, $t$ vertices $w_i$ and $3td/2$ auxiliary vertices give a graph of maximum degree $\Delta$, minimum degree two and order $7t+3td/2=(3\Delta+5)t/2$.

Consider first the two path collections $\{a_i,b_i,c_i\}$, $\{a'_i,b'_{i+1},c'_{i+2}\}$ and the matching $x_ix'_i$ between them. A cycle traverses the matching an even number of times, and consecutive matching edges are impossible. Hence there is no triangle, and a four-cycle would require two original neighbours whose primed copies are adjacent. Original neighbours have the same index, whereas adjacent primed vertices have different indices.
The vertices $w_i$ and the vertices added for auxiliary edges form an independent set. Each has two neighbours in distinct original paths, so these neighbours are nonadjacent and have no common neighbour in the two path collections. Thus a triangle or four-cycle cannot contain just one remaining vertex. A four-cycle containing two would repeat a neighbour pair. This is impossible since the $w_i$ use distinct pairs of different letters and the simple auxiliary graphs use pairs of one letter. The girth is therefore at least five. Open twins would have at least two common neighbours and give a four-cycle. Closed twins would be adjacent and have a common neighbour, giving a triangle.
The set $C$ totally dominates the graph. Its own traces are the distinct closed neighbourhoods within the original paths. The primed vertices have distinct singleton traces, and all other outside traces are distinct pairs from different paths. All four conditions of Theorem~\ref{th:count} hold, so $\tid(G)=3t$.

We claim that no two vertices of degree two are adjacent. Every degree-two vertex has both its neighbours among the original vertices or the $b'_i$. The degree restrictions are the relevant local conditions in \cite{JS} for our girth assumption. We check the distances directly. For adjacent $u,v$, triangle-freeness gives $|N[u]\dif N[v]|=d(u)+d(v)-2\ge3$. Nonadjacent vertices have at most one common neighbour, giving symmetric difference at least four. Every closed neighbourhood has size at least three. Hence the entire vertex set is an error-correcting identifying code.

Let $S$ be any error-correcting identifying code. If $v$ has degree two, all three members of $N[v]$ must lie in $S$. Applying this to $a'_i,c'_i,w_i$ and the vertices added for auxiliary edges forces every vertex except possibly the $b_i$.
For every $i$, the vertex $a'_{i-1}$ has neighbours $a_{i-1},b'_i$ and $b'_i$ has neighbours $a'_{i-1},c'_{i+1},b_i$. Hence $N[a'_{i-1}]\dif N[b'_i]=\{a_{i-1},b_i,c'_{i+1}\}$. All three must be present to give distance at least three between these two traces. Since $i$ was arbitrary, every $b_i$ belongs to $S$. Thus $\eid(G)=n$, and $\tid(G)=3t$. As $t$ ranges over the permitted even integers the orders are distinct.
\end{proof}

\paragraph*{Declaration of generative AI and AI-assisted technologies in the manuscript preparation process.} During the preparation of this manuscript, the authors used GPT-6.1 Sol to assist in discussing proof strategies. The authors reviewed and edited the manuscript, verified the mathematical arguments, and take full responsibility for the published article.

\paragraph*{Declaration of competing interest.} The authors declare that they have no known competing financial interests or personal relationships that could have appeared to influence the work reported in this paper.

\paragraph*{Data availability.} This manuscript has no associated data.

\bibliographystyle{plain}
\bibliography{references}

@article{CW,
  author         = {D. Chakraborty and A. K. Wagler},
  title          = {On full-separating sets and related codes in graphs},
  journal        = {Discrete Applied Mathematics},
  year           = {2026},
  volume         = {379},
  pages          = {551--569},
  doi            = {10.1016/j.dam.2025.10.001}
}

@article{FL22,
  author         = {F. Foucaud and T. Lehtil{\"a}},
  title          = {Revisiting and improving upper bounds for identifying codes},
  journal        = {SIAM Journal on Discrete Mathematics},
  year           = {2022},
  volume         = {36},
  pages          = {2619--2634},
  doi            = {10.1137/22M148999X}
}

@article{FL23,
  author         = {F. Foucaud and T. Lehtil{\"a}},
  title          = {Bounds and extremal graphs for total dominating identifying codes},
  journal        = {The Electronic Journal of Combinatorics},
  year           = {2023},
  volume         = {30},
  number         = {3},
  pages          = {P3.15},
  doi            = {10.37236/11342}
}

@article{GKM,
  author         = {S. Gravier and R. Klasing and J. Moncel},
  title          = {Hardness results and approximation algorithms for identifying codes and locating-dominating codes in graphs},
  journal        = {Algorithmic Operations Research},
  year           = {2008},
  volume         = {3},
  pages          = {43--50}
}

@article{HHH,
  author         = {T. W. Haynes and M. A. Henning and J. Howard},
  title          = {Locating and total dominating sets in trees},
  journal        = {Discrete Applied Mathematics},
  year           = {2006},
  volume         = {154},
  pages          = {1293--1300},
  doi            = {10.1016/j.dam.2006.01.002}
}

@article{JR,
  author         = {Jafari Rad, N. and H. Rahbani},
  title          = {Bounds on the locating-domination number and differentiating-total domination number in trees},
  journal        = {Discussiones Mathematicae Graph Theory},
  year           = {2018},
  volume         = {38},
  pages          = {455--462},
  doi            = {10.7151/dmgt.2012}
}

@misc{JS,
  author         = {D. Jean and S. Seo},
  title          = {Error-correcting identifying codes},
  year           = {2022},
  eprint         = {2204.11362},
  archivePrefix  = {arXiv},
  howpublished   = {\href{https://arxiv.org/abs/2204.11362}{arXiv:2204.11362}}
}

@article{KCL,
  author         = {M. G. Karpovsky and K. Chakrabarty and L. B. Levitin},
  title          = {On a new class of codes for identifying vertices in graphs},
  journal        = {IEEE Transactions on Information Theory},
  year           = {1998},
  volume         = {44},
  pages          = {599--611},
  doi            = {10.1109/18.661507}
}

@article{NLG,
  author         = {W. Ning and M. Lu and J. Guo},
  title          = {Bounds on the differentiating-total domination number of a tree},
  journal        = {Discrete Applied Mathematics},
  year           = {2016},
  volume         = {200},
  pages          = {153--160},
  doi            = {10.1016/j.dam.2015.06.029}
}

@article{Slater,
  author         = {P. J. Slater},
  title          = {Domination and location in acyclic graphs},
  journal        = {Networks},
  year           = {1987},
  volume         = {17},
  pages          = {55--64},
  doi            = {10.1002/net.3230170105}
}

\end{document}